\documentclass[11pt]{article}
\usepackage[hmargin=25mm,vmargin=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\PP}{\mathbb P}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\st}{\mathrm{st}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Sing}{\operatorname{Sing}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Bl}{\operatorname{Bl}}
\newcommand{\HH}{H_{\st}}
\newcommand{\h}{h_{\st}^{2,3}}
\newcommand{\one}{\mathbf1}
\hypersetup{pdftitle={Fivefold stringy signs by exceptional prime count},
  pdfauthor={Taejun Kim},pdfsubject={The range at simultaneous minima}}
\title{Fivefold stringy signs by exceptional prime count\\[3pt]
\large The range of $\h$ at simultaneous minima}
\author{Taejun Kim}
\date{14 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Fix the minimum number $m$ of exceptional prime divisors and the minimum number $k$ of those with positive discrepancy. Among complex projective Gorenstein canonical fivefolds with polynomial stringy $E$-function, $h_{\mathrm{st}}^{2,3}$ takes every integer value for $m\ge k>0$ and exactly the nonnegative integer values for $m\ge k=0$. Each value is realized on a fivefold admitting one resolution that attains both minima under both normal crossings conventions. We also give fixed-resolution tests for polynomiality and negativity.
\end{abstract}

\section{The range at fixed minima}\label{scope}
In their 2026 preprint Huang and Satriano classify the universally
nonnegative positions and construct a fivefold with
polynomial stringy $E$-function and $\h=-1$ \cite[Theorems A, B and 6.1]{HS}.
Dais places that example in a family which also gives $\h=-5$
\cite[Proposition 5.1 and Sec.~6]{Dais}. We ask how far the value can
vary when two exceptional divisor counts are prescribed and must be
minimal on the target. An extra blowup of a resolution can change
its counts while leaving the target and all stringy coefficients fixed.

\subsection{Targets and resolutions}
Work over $\C$. Throughout, $X$ is an irreducible normal projective
Gorenstein canonical fivefold. Write
\[
 t=uv,\quad S_j=1+t+\cdots+t^{j-1}\ (j\ge1),\quad
 H(V)=E_c(V;-u,-v),\quad \HH(X)=E_{\st}(X;-u,-v).
\]
Here $E_c$ is the compactly supported Hodge--Deligne polynomial.
For smooth projective $V$, $[u^pv^q]H(V)=h^{p,q}(V)$.
By \emph{polynomiality} we mean $\HH(X)\in\ZZ[u,v]$, in the two
independent variables. Then $h_{\st}^{p,q}(X)=[u^pv^q]\HH(X)$.
When testing polynomiality or computing an individual coefficient
without this assumption we use the Taylor expansion at the origin.

An admissible map $f:Y\to X$ is a projective birational morphism
from a smooth projective variety $Y$. We require an isomorphism over
$X_{\rm reg}$ and impose one of the two conventions below. List every $f$-exceptional
prime divisor $D_i$, once per prime on $Y$. Put
\[
 K_Y=f^*K_X+\sum_i a_iD_i,\qquad a_i\in\ZZ_{\ge0},\qquad
 I=\{i:a_i>0\},\qquad m(f)=\#\{D_i\},\quad k(f)=|I|.
\]
Call a prime positive if $a_i>0$ and crepant if $a_i=0$.
\begin{description}
\item[Strict.] The reduced inverse image of $\Sing X$ is a pure
divisor with simple normal crossings (SNC).
\item[Positive SNC (pSNC).] Only the reduced union of the positive
primes must be SNC. The crepant locus need not satisfy an SNC
condition, and there may be an exceptional locus of codimension at least two
in $Y$ outside the divisorial part.
\end{description}
Empty support is allowed. For smooth $X$ the isomorphism requirement
forces the identity up to isomorphism. For a chosen class $\mathcal R$
write $m_{\min}^{\mathcal R}(X)$ and $k_{\min}^{\mathcal R}(X)$ for
the minima of the two counts over that class. Projective log
resolution ensures that both classes are nonempty.

\paragraph{Why both minima occur on one map.}
Let $z(X)$ count the normalized divisorial valuations of discrepancy
zero whose centre on $X$ has codimension at least two. We count
$\operatorname{ord}_E$ once, independently of the model carrying $E$.
For such a valuation $v$, if its centre on $Y$ had codimension
at least two, then
\[
 a(v,X)=a(v,Y)+\sum_i a_i v(D_i)>0
\]
by smoothness of $Y$ and effectivity of $K_{Y/X}$. Thus $v$ is the
order along a prime of $Y$, necessarily exceptional and crepant.
Conversely each such prime represents one of these valuations.
In particular $z(X)$ is finite and $m(f)=k(f)+z(X)$ for every map.
Within either class, minimizing either count minimizes both. This
argument does not identify the minima of the two classes for general $X$.

\begin{theorem}[Realizable range]\label{exist}
Fix integers $m\ge k\ge0$ and take $\mathcal R$ to be strict or pSNC.
As $X$ varies among the fivefolds above with bivariate polynomial
$\HH(X)$, one has
\[
 \left\{\h(X):
 (m_{\min}^{\mathcal R}(X),k_{\min}^{\mathcal R}(X))=(m,k)\right\}
 =
 \begin{cases}
   \ZZ & k>0,\\
   \ZZ_{\ge0} & k=0.
 \end{cases}
\]
Every value on the right occurs on a target with a common minimizing
map for \emph{both} classes. On that map
the primes are disjoint, $k$ of discrepancy one and $m-k$ crepant.
The same ranges hold if we require only the existence of an
admissible map with counts $(m,k)$.
\end{theorem}

\paragraph{Scope and dependencies.}
Section~\ref{minima} proves Theorem~\ref{exist} using \eqref{closed}
independently of the 2026 preprints
\cite{HS,Dais,Kim}. We prescribe only $\h$ at fixed $(m,k)$.
Symmetry determines its transpose. We make no claim about realizing
arbitrary Hodge data, discrepancy lists or incidences.

Sections~\ref{fixed}--\ref{ic} study a specified map, writing
$m,k$ for its counts. The sign formula and polynomiality tests
are separate. The reduction from negativity anywhere in the
polynomial to the sign of $\h$ uses \cite{HS} for $(2,2)$.
We use \cite{Kim} for the partial complement convention and revisit
examples from \cite{HS,Dais} in Section~\ref{examples}.

\subsection{The formula in both conventions}\label{formula}
Write $\HH=\HH(X)$ and $D_J=\bigcap_{j\in J}D_j$ for $J\subseteq I$,
with $D_\emptyset=Y$. We sum over all connected components.
In the strict open formula the stratum with
exactly the positive labels $J$ and zero labels $L$ has factor
$\prod_{j\in J}S_{a_j+1}^{-1}$ for \emph{every} $L$. Summing over $L$
restores the full locally closed stratum $D_J^+$ obtained by removing
just the other positive primes.
Thus Batyrev's formula \cite[Sec.~3]{Bat} and inclusion--exclusion give
\begin{equation}\label{closed}
 \HH=\sum_{J\subseteq I}\frac{H(D_J^+)}{\prod_{j\in J}S_{a_j+1}}
 =\sum_{J\subseteq I}H(D_J)\prod_{j\in J}F_j,\qquad
 F_j=S_{a_j+1}^{-1}-1=-tS_{a_j}/S_{a_j+1}.
\end{equation}
For pSNC, apply strong log principalization \cite[Ch.~3]{KolRes} to
the pulled-back ideal $\mathcal I_{\Sing X}\mathcal O_Y$, where
$\Sing X$ is given its reduced structure. This gives a sequence $r:\widetilde Y\to Y$ of blowups in smooth centres
over $\Sing X$ such that $((fr)^{-1}(\Sing X))_{\rm red}$ is an SNC
divisor. Thus $r$ is an isomorphism over $f^{-1}(X_{\rm reg})$
and $fr$ is strict. For $A=K_{Y/X}$ the change of variables formula
\cite[Lemma 3.3 and Remark~(6.6)]{DL} identifies the motivic integral of
$\mathbb L^{-\operatorname{ord} A}$ on arcs of $Y$ with the analogous
integral for $r^*A+K_{\widetilde Y/Y}=K_{\widetilde Y/X}$.
Both divisors have SNC support. With $\mathbb L=[\mathbb A^1]$,
multiply both integrals by $\mathbb L^5$ to normalize the measure.
After Hodge realization, each contacted component of coefficient $a$
contributes $\sum_{n\ge1}(t-1)t^{-n(a+1)}=1/S_{a+1}$.
Since $H(V)t^{-b}$ has total degree at most $2(\dim V-b)$, realization
is continuous from the dimension filtration to the completion of
$\ZZ[u,v,t^{-1}]$ with respect to the filtration by total degree at
most $m$ as $m\to-\infty$.
Thus the two expansions at infinity agree. Clearing denominators
gives equality in $\QQ(u,v)$ before expansion at the origin.

Crepant primes remain part of $Y$ and the $D_J$ are unpunctured
along them. The open set $U=Y\setminus\bigcup_{i\in I}D_i$ can
differ from $X_{\rm reg}$. In particular \eqref{closed} gives
$\HH=H(Y)$ for $k(f)=0$, even for a small crepant resolution.

\paragraph{Which entries?}
Each term of the closed-stratum sum on the right of \eqref{closed}
satisfies duality since
$F_i(1/t)=F_i(t)/t$ and $\dim D_J=5-|J|$ for nonempty strata.
Hence $\HH(u,v)=t^5\HH(1/u,1/v)$, and conjugation exchanges $u,v$.
Polynomiality puts the support in $[0,5]^2$. Reflect and transpose
to $p\le q$, $p+q\le5$. For $p=0$ use $H(Y)$. Nonnegativity
for $p=1$ follows by symmetry from Olano \cite[Theorem B]{Ola}.
For $(2,2)$ we invoke Huang--Satriano \cite[Theorem B]{HS}
for projective Gorenstein canonical varieties.
This leaves only $(2,3)$, whose orbit is precisely $(2,3),(3,2)$.
In particular $(3,3)$ is dual to $(2,2)$. One cannot use this finite
reduction for a nonpolynomial expansion.

\section{Construction and proof of Theorem~\ref{exist}}\label{minima}
Integrality follows from \eqref{closed}, since each denominator
has constant term one. If $k=0$ on a minimizing map, or just on
a map of the indicated counts, then $\h=h^{2,3}(Y)\ge0$.
It remains to realize every value claimed. Put $z=m-k$.

\subsection{A hypersurface with disjoint singular centres}
For $k>0$ take a line $L$, $k-1$ points $P_i$ and $z$ points $P'_j$
in $\PP^5$, all centres pairwise disjoint. Assign multiplicities
$2,3,4$ respectively. For $k=0< m$ take only the $z$ points $P'_j$
of multiplicity four. In the formulas below omit every absent group,
including the line when $k=0$. The completely smooth case $m=0$
will start directly from $\PP^5$.

Assume $m>0$. Write $\pi:B\to\PP^5$ for the blowup of the union,
$E_Z$ for the exceptional divisor over a centre $Z$ of multiplicity
$r_Z$, and $H_0$ for the pulled back hyperplane. Choose a general
member
\[
 T\in\left|dH_0-\sum_Z r_Z E_Z\right|,\qquad d\gg0 .
\]
To see very ampleness, the projections from the linear centres
embed $B$, together with $\pi$, in the product of $\PP^5$ and
the projection spaces. Indeed the blowup of one centre is the
closed graph of its projection, and the fibre product of these
graphs is $B$ since the centres are disjoint. Each projection
hyperplane pulls back to $H_0-E_Z$. The displayed class is therefore
very ample for $d>\sum_Z r_Z$, by restriction from the product.

The normal leading forms can be chosen independently for $d\gg0$.
Write $\mathcal I_Z$ for the ideal of $Z$ and $\pi_Z:E_Z\to Z$
for the projection. The blowup and projective bundle formulas give
\[
 \pi_*\mathcal O_B(-\textstyle\sum_Z r_ZE_Z)
       =\bigcap_Z\mathcal I_Z^{r_Z},\qquad
 (\pi_Z)_*\mathcal O_{E_Z}(-r_Z E_Z)
       =\operatorname{Sym}^{r_Z}N^*_{Z/\PP^5}.
\]
Here $E_Z=\PP(N_{Z/\PP^5})$ parametrizes lines and $-E_Z$ restricts
to the dual tautological bundle. Restriction to the exceptional divisors
is the leading-term map in the exact sequence
\[
 0\longrightarrow\bigcap_Z\mathcal I_Z^{r_Z+1}
 \longrightarrow\bigcap_Z\mathcal I_Z^{r_Z}
 \longrightarrow\bigoplus_Z\operatorname{Sym}^{r_Z}
             N^*_{Z/\PP^5}\longrightarrow0 ,
\]
by disjointness and regular embedding, with the last sheaves extended
by zero. After twisting by $d$, Serre vanishing kills $H^1$ of the
kernel. Thus the restriction on global sections is onto the full
direct sum. These leading forms define $A_Z=T\cap E_Z$.
At a point centre we get a general cubic or quartic threefold in $\PP^4$.
For the line,
\[
 N_{L/\PP^5}=\mathcal O_L(1)^{\oplus4},\qquad
 E_L=\PP^1\times\PP^3,\qquad
 \mathcal O_B(E_L)|_{E_L}=\mathcal O(1,-1).
\]
Hence $A=A_L$ has bidegree $(\ell,2)$ with $\ell=d-2$.

In normal coordinates $w$ to a centre the equation downstairs starts
with a form $F_{r_Z}(w)$ whose coefficients may vary on the centre.
In a blowup chart $w=\rho\,\xi$ it becomes
$\rho^{r_Z}(F_{r_Z}(\xi)+\rho\,G)$, with one coordinate of $\xi$
equal to one. For the line we may require that the symmetric
$4\times4$ matrix of the form have $4\ell$ simple determinant zeros.
This open condition holds for diagonal entries of degree $\ell$
with simple, pairwise disjoint zero sets. The rank at each zero
is three, since rank at most two would kill the determinant
differential. Thus the leading form is nonzero in every fibre.
At each zero let $v_0$ span the kernel of the local matrix $Q$.
Then $\operatorname{adj}(Q)$ is a nonzero multiple of $v_0v_0^{\mathsf t}$.
Since $d(\det Q)=\operatorname{tr}(\operatorname{adj}(Q)\,dQ)\ne0$,
the base derivative $v_0^{\mathsf t}(dQ)v_0$ at the vertex is nonzero.
Each such fibre has one ordinary double point and the total threefold
$A$ is smooth there.

By Bertini and the preceding open conditions, $T$ and each $A_Z$
are smooth and irreducible, and $T$ meets each $E_Z$ transversely.
The chart equation shows that the degree-$d$ hypersurface $V$ downstairs
has multiplicity exactly $r_Z$ along $Z$ and strict transform $T$.
Thus $V=\pi(T)$ and its reduced singular locus
is the union of the assigned centres. Off the centres the map is an
isomorphism, while the equations have order at least two at all
points of the centres. The hypersurface is Gorenstein, and normal
by Serre's criterion since its singular set has codimension at least
three. For $f_T=\pi|_T$ we have
\begin{align*}
 K_B &= \pi^*K_{\PP^5}+3E_L+4\sum_i E_{P_i}+4\sum_j E_{P'_j},\\
 \pi^*V &= T+2E_L+3\sum_i E_{P_i}+4\sum_j E_{P'_j},\\
 K_T &= f_T^*K_V+A_L+\sum_i A_{P_i}
\end{align*}
by the blowup formula and adjunction. In particular the quartic
sections are crepant. The map is a strict resolution, and any
divisor exceptional over its smooth source has positive discrepancy
over $V$ by the discrepancy formula in Section~\ref{scope}.
Thus $V$ is canonical and is terminal near the line and the cubic
centres. The same holds after taking the product
\[
 X_0=V\times\PP^1,\qquad
 f_0=f_T\times\mathrm{id}:Y_0=T\times\PP^1\longrightarrow X_0.
\]
Indeed the canonical class from the second factor cancels. The
exceptional primes are exactly $A_Z\times\PP^1$, so $f_0$ has
counts $(m,k)$.

\subsection{The initial coefficient}
The ambient blowup $B$ has only diagonal cohomology by the blowup
formula. Weak Lefschetz for the smooth ample fourfold $T\subset B$
gives $H^1(T)=H^3(T)=0$, and Poincar\'e duality gives $H^5(T)=0$.
Thus $h^{2,3}(Y_0)=0$ by K\"unneth.

When the line occurs, a smooth quadric surface has Euler number
four, and the rank-three cone has Euler number three since removing
its vertex gives an affine-line bundle over a conic. The family is
smooth away from the $4\ell$ special values, so
\[
 \chi_{\rm top}(A)=4(2-4\ell)+3(4\ell)=8-4\ell .
\]
Weak Lefschetz gives $b_1(A)=0$, $b_2(A)=h^{1,1}(A)=2$.
Adjunction gives $K_A=\mathcal O_A(\ell-2,-2)$, which has no
sections by restriction to general fibres. Consequently
$b_3(A)=6-\chi_{\rm top}(A)=2h^{1,2}(A)$.
For a smooth cubic threefold $A_{P_i}$, the Euler number is
$3[x^3](1+x)^5/(1+3x)=-6$. Its canonical bundle is negative
and weak Lefschetz gives $b_1=0$, $b_2=h^{1,1}=1$. We obtain
\begin{align*}
 H(A)&=1+2t+2t^2+t^3+(2\ell-1)t(u+v),\\
 H(A_{P_i})&=S_4+5t(u+v).
\end{align*}
In \eqref{closed} the disjoint positive primes have factor
$-t/(1+t)$, cancelled by the $\PP^1$ in each prime. Thus
\begin{equation}\label{initial}
 \HH(X_0)=(1+t)H(T)-t\sum_{r_Z<4} H(A_Z),\qquad
 \h(X_0)=-M,\quad
 M=\begin{cases}2d-5+5(k-1)& k>0,\\0& k=0.\end{cases}
\end{equation}
This proves bivariate polynomiality on the fivefold without
requiring it on $V$. For $k=0<m$ the sum is empty and all $z$
quartic sections are present on the crepant resolution.

\subsection{Forcing both minima}\label{purity}
Local factoriality here concerns the Zariski local rings.
Integral weak Lefschetz gives $H^2(B,\ZZ)\simeq H^2(T,\ZZ)$.
On both spaces $H^1(\mathcal O)=H^2(\mathcal O)=0$ by the same
cohomology calculation. The exponential sequence and GAGA give
$\Pic(B)\simeq\Pic(T)$, also a case of Grothendieck--Lefschetz
\cite{SGA}. The blowup description of $B$ and the projective bundle
formula for $Y_0$ now show that $\Pic(Y_0)$ is generated by the
two pulled back hyperplanes and the classes of $A_Z\times\PP^1$.

Let $P$ be a prime Weil divisor on $X_0$ and let $H_1,H_2$ be
Cartier divisors pulled back from hyperplanes on $\PP^5,\PP^1$.
The strict transform $\widetilde P$ is Cartier, so for integers $b_i,c_Z$
and a rational function $\phi$ we have
\[
 \widetilde P=f_0^*(b_1H_1+b_2H_2)+\sum_Z c_Z(A_Z\times\PP^1)
                +\operatorname{div}_{Y_0}(\phi).
\]
Pushing forward gives $P=b_1H_1+b_2H_2+\operatorname{div}_{X_0}(\phi)$
since $f_0$ is an isomorphism in codimension one on the target.
Thus $P$ is Cartier. Every height-one prime of $\mathcal O_{X_0,x}$
comes from a codimension-one point of $X_0$ specializing to $x$.
The closure of this point is a prime Weil divisor whose ideal at $x$
is the given prime. Since the divisor is Cartier, the prime is
principal. Thus every Zariski local ring of $X_0$ is a UFD.

Analytic local factoriality can fail. When the line occurs, at a
general point of $L\times\PP^1$ the transverse Hessian is invertible.
The equation lies in $(w)^2$ for four normal variables $w$ and two
parameters $s$. Write it as $w^{\mathsf t}B(w,s)w$ with $B$ symmetric
and $B(0,0)=I_4$ after a constant basis change. The convergent matrix
square root gives new coordinates $(B^{1/2}w,s)$ with identity
differential. A linear change gives $x_1x_2=x_3x_4$ with two free
parameters. The analytic height-one prime
$(x_1,x_3)$ needs two generators, as seen modulo the square of the
maximal ideal.

Consider any admissible $f':Y'\to X_0$, including pSNC maps.
Every fibre over a singular closed point has positive dimension.
Otherwise properness and upper semicontinuity give a finite birational
map nearby, an isomorphism by normality, contradicting smoothness
of $Y'$. Stein factorization gives connected fibres. Thus each closed
point in such a fibre lies on a positive-dimensional component and
hence on a contracted integral curve by hyperplane cuts.

Projectivity gives a relatively anti-ample Cartier divisor $D$ on $Y'$.
Since $f'_*D$ is Cartier, $E=D-f'^*(f'_*D)$ is exceptional and
relatively anti-ample. As $-E$ is relatively nef and $f'_*E=0$,
negativity gives $E\ge0$ \cite[Lemma~3.39]{Mori}. A contracted
curve $C$ through a point outside its support would have
$E\cdot C\ge0$, a contradiction. Hence
\[
 \operatorname{Exc}(f')=f'^{-1}(\Sing X_0)=\operatorname{Supp}E
\]
as sets, proving purity even for pSNC
\cite[Lemma A.1(2), printed (A.1.2)]{GKKP}.
The finitely many prime images are closed, irreducible and cover
$\Sing X_0$. Each lies in just one of its $m$ disjoint components,
so each component is dominated by a distinct prime. Over the $k$
components with terminal neighbourhoods these primes have positive
discrepancy. Thus $m(f')\ge m$ and $k(f')\ge k$. The strict map
$f_0$ attains both bounds, so for either class $\mathcal R$ we have
$(m_{\min}^{\mathcal R}(X_0),k_{\min}^{\mathcal R}(X_0))=(m,k)$.

For $m=k=0$ set $X_0=Y_0=\PP^5$ and $f_0=\mathrm{id}$. Then $M=0$,
$\HH(X_0)=S_6$, and both minima vanish.

\subsection{Adjusting the value by changing the target}
Let $n$ be the desired integer. For $k>0$, $M$ tends to infinity
with $d$. Take $d$ large enough for the construction and for
$g=n+M\ge0$. For $k=0$ set $g=n\ge0$. Blow up a smooth point
$x$ of $X_0$, then blow up a smooth curve $C_g$ in the exceptional
$\PP^4$. Inside a linear $\PP^3$
choose a smooth quadric surface $\PP^1\times\PP^1$ and take a
general curve of bidegree $(2,g+1)$. This system is very ample,
so the curve is smooth and irreducible, of genus
$(2-1)(g+1-1)=g$ by adjunction. For $g=0$ this is a rational
curve of bidegree $(2,1)$.

Write $\sigma:X=\Bl_{C_g}(\Bl_x X_0)\to X_0$ for the composite.
The opens $\sigma^{-1}(X_0\setminus\{x\})$ and
$\sigma^{-1}(X_{0,\rm reg})$ cover $X$. The first is unchanged
and the second is smooth. Thus $X$ is again projective, Gorenstein
canonical and Zariski locally factorial, with the same singular locus.
Perform the same blowups on $Y_0$ via the isomorphism over $X_{0,\rm reg}$.
The resulting smooth projective $Y$ maps to $X$ by $f_0$ on the
unchanged open and by an isomorphism on the modified open.
In particular neither new divisor is exceptional for $Y\to X$.
This projective birational map is strict with the original primes
and discrepancies.
For $m>0$, Section~\ref{purity} applied to $X$ forces the same lower
bounds for every competitor. For $m=0$, admissibility over
$X_{\rm reg}=X$ forces the identity up to isomorphism.
The lifted map attains both minima in either case.

The centres have codimensions five and four in succession.
Only $H(Y)$ in \eqref{closed} changes, by
\[
 \HH(X)-\HH(X_0)=(t+t^2+t^3+t^4)
       +(t+t^2+t^3)\bigl(1+g(u+v)+t\bigr).
\]
This preserves bivariate polynomiality. Only $gt^2v$ contributes
to the $u^2v^3$ increment, giving $-M+g=n$.
The change of target is essential to this increment. A refinement
over a fixed $X$ preserves $\HH(X)$ by resolution independence.
This completes the proof of Theorem~\ref{exist}.\hfill$\square$

\section{One joint rank calculation for every count}\label{fixed}
Relabel the positive primes by $1,\ldots,k$ for the rest of the
paper. Let $q_i=h^{0,1}(D_i)$, $c_i=h^{1,2}(D_i)$,
$r_{ij}=h^{0,1}(D_{ij})$, $s_{ij}=h^{1,2}(D_{ij})$,
$Q=\sum q_i$, $Q_1=\sum_{a_i=1}q_i$, $R=\sum_{i<j}r_{ij}$,
$C=\sum c_i$, $y=h^{2,3}(Y)$ and $b=h^{1,2}(Y)$. Indices in sums
are positive primes. The ranks in this row are complex dimensions on one
Hodge type. The weight-five row for $U$ contains the complex
\begin{equation}\label{row}
 A=\bigoplus_{i<j}H^{0,1}(D_{ij})(-2)
 \xrightarrow{B} V=\bigoplus_iH^{1,2}(D_i)(-1)
 \xrightarrow{G} W=H^{2,3}(Y).
\end{equation}
Here $(-d)$ adds $(d,d)$. In the $ij$ column put minus the Gysin to
$D_i$, plus the Gysin to $D_j$. Sum the Gysin maps in $G$.
Functoriality gives $GB=0$. No depth-three term reaches this type.
For $e=\rk B$ and $g=\rk G$,
\[
 (\beta_0,\beta_1,\beta_2)=(y-g,C-g-e,R-e),\qquad
 \beta_j=h^{2,3}(\Gr^W_5 H^{5-j}(U,\QQ)).
\]
The second statement uses Deligne's ordinary-cohomology weight
spectral sequence and degeneration at $E_2$ \cite{Del}.
These are respectively the dimensions of $\operatorname{coker}G$,
$\ker G/\im B$, and $\ker B$.

\begin{theorem}[Fixed map, all counts]\label{sign}
For the coefficient at the origin,
\[
 \h=\beta_0-\beta_1+\beta_2+Q_1=y-C+R+Q_1.
\]
Thus $\h<0$ exactly when $\beta_1>\beta_0+\beta_2+Q_1$.
Equality gives $\h=0$.
\end{theorem}
\begin{proof}
Expand $F_i=-t+\one_{a_i=1}t^2+O(t^3)$ in \eqref{closed}.
The singleton terms contribute $-C+Q_1$ and the pairs contribute
$R$. All deeper terms are divisible by $t^3$. Now $y-C+R$ is the
Euler characteristic of \eqref{row}.
\end{proof}

For a strict resolution of a terminal target, the stratum formula
also follows from \cite[Remark 1.7]{Ola} by transposition.
Under polynomiality, Section~\ref{formula} and \cite[Theorem B]{HS}
make the same strict inequality equivalent to the existence of
any negative entry.

For $k=0$ only $W$ remains. For $k=1$ the left space is zero.
Pair columns incident to one prime share a summand of $V$.
For example the three columns of an oriented scalar triangle
have joint rank two. Likewise $\rk G$ is the dimension of a sum of
images. Adding an image $L$ to a prior image $P$ increases the rank
by $\dim L-\dim(L\cap P)$. At fixed discrepancies and stratum
Hodge numbers, these ranks cancel in the sign formula.

\paragraph{Rank and depth.}
Use the partial complements and multiplicities of
\cite[(1) and Sec.~2]{Kim}, extending the definition to pSNC by
deleting only positive primes. Set $U_S=Y\setminus\bigcup_{i\in S}D_i$
and define
\[
 R_-(f)=\sum_{S\subseteq I}\Big(\prod_{i\in S}a_i\Big)
 \sum_{\substack{d>0\ {\rm odd}\\j\ge0}}\dim_\QQ\Gr^W_{j+d}H^j(U_S).
\]
Here depth is the excess of weight over cohomological degree.
For $\h=-l<0$ the summand $S=I$ in degree four and weight five gives
$R_-(f)\ge2(\prod_{i\in I}a_i)(l+\beta_0+\beta_2+Q_1)$ by conjugation.
For $k=1$ one has only depths zero and one, so $R_-(f)$ equals
$a_1$ times the total dimension of the Gysin kernel in all degrees.
In weight seven the map $H^{2,3}(D_1)(-1)\to H^{3,4}(Y)$
has kernel of dimension at least $c_1-b$ by duality and
conjugation on $D_1$ and $Y$. Hard Lefschetz gives $y\ge b$.
Since $c_1=y+Q_1+l$ and $\beta_1=l+\beta_0+Q_1$, we obtain
\begin{equation}\label{rank}
 R_-(f)\ge 2a_1\big(2l+2Q_1+\beta_0+y-b\big)\ge4a_1l .
\end{equation}
The bound counts distinct weights and conjugate types.
Section~\ref{examples} gives equality for $l=1,5$. Independently,
the largest number of positive primes meeting at a point,
$\max\{|J|:J\subseteq I,\ D_J\ne\emptyset\}$, can be one for
arbitrarily large $k$ by Theorem~\ref{exist}.

\section{An isolated positive prime of higher discrepancy}

\begin{lemma}\label{morilemma}
Let $T$ be a smooth projective fourfold with a morphism $p:T\to X$
to a projective variety $X$.
Suppose $K_T=p^*L+hN$ for line bundles $L,N$ and an integer $h\ge3$.
Assume that through a general point of $T$ there passes an integral
curve $C$ contracted by $p$ with $K_T\cdot C<0$.
Then $N\cup:H^3(T,\QQ)\to H^5(T,\QQ)$ is an isomorphism.
\end{lemma}
\begin{proof}
For $H$ ample on $X$, the face $\overline{\mathrm{NE}}(T)\cap(p^*H)^\perp$
contains a $K_T$-negative class by hypothesis. The cone and
contraction theorems \cite{Mori} give a $K_T$-negative extremal ray
$R$ in this face and its contraction over $X$.
Every integral curve on $R$ has anticanonical degree a positive
multiple of $h$. Thus the least such degree on rational curves,
the length $\ell(R)$, is at least $h$. For an
exceptional component $E$ and a fibre component $F\subset E$ the
Ionescu--Wi\'sniewski inequality \cite[(1)]{HN} reads
\begin{equation}\label{length}
 \dim E+\dim F\ \ge\ \dim T+\ell(R)-1 ,
\end{equation}
with $E=T$ for a contraction of fibre type. In the birational case
both dimensions are at most three, so both equal three and
$\ell(R)=h=3$. Thus a prime divisor $P$ contracts to a point.
Negativity gives $P\cdot R<0$, since a nonzero effective exceptional
divisor cannot be relatively nef. Every contracted curve therefore
lies in $P$, which is the whole exceptional locus by connectedness
of fibres. For this non-nef ray Andreatta--Occhetta
\cite[Theorem 1.1 and Sec.~3]{AO} obtain
$(P,\mathcal O_P(P))\simeq(\PP^3,\mathcal O(-1))$.
Their blowdown contracts exactly $R$, so by uniqueness the contraction
$\sigma:T\to T'$ is the blowup of a smooth point on a smooth projective fourfold.

Write $p=p'\circ\sigma$. The blowup splitting
$\Pic(T)=\sigma^*\Pic(T')\oplus\ZZ[P]$ gives $N=\sigma^*N'+b_P P$.
Comparing the two summands in
\[
 \sigma^*K_{T'}+3P=K_T=\sigma^*(p'^*L+3N')+3b_P P
\]
gives $b_P=1$, hence $N=\sigma^*N'+P$ and $K_{T'}=p'^*L+3N'$
without any torsion assumption.
Choose $C$ as in the hypothesis through a general $x\notin P$.
It is the strict transform of the integral curve $C'=\sigma(C)_{\rm red}$,
so $\sigma_*[C]=[C']$ and $P\cdot C\ge0$.
Thus $C'$ is $p'$-contracted through a general point and
$K_{T'}\cdot C'=K_T\cdot C-3P\cdot C<0$.
The blowup formula identifies
$H^3$ and $H^5$ by pullback, and $P$ cups trivially with pullbacks of
$H^3$ since it maps to a point.
Thus cup product by $N$ corresponds to that by $N'$. Each step
lowers the Picard number and preserves the hypothesis, so we reach a
contraction of fibre type. Relabel it $\pi:T\to B$, with bundle $N$.
Here $B$ is normal, $\pi$ has connected fibres and $p$ factors
through $\pi$. Hence $-N$ is relatively ample.

Applying \eqref{length} to the general fibre gives $\dim B\le2$.
For $B$ a point use hard Lefschetz. For a curve the
general fibre is a smooth Fano threefold of index divisible by $h$,
thus $\PP^3$ or a smooth quadric by Kobayashi--Ochiai \cite{KO}.
It has zero third cohomology. Consequently every third cohomology
class restricts to zero over a general hyperplane section of $B$.

For $\dim B=2$ a general fibre is $\PP^2$ by the same index theorem,
$h=3$ and $-N$ is the hyperplane class on it. Fibres of dimension
at least three occur over at most finitely many points, since otherwise
their union would have dimension four over a proper subset of $B$.
Choose a general very ample curve $C_B$ in the normal surface $B$
avoiding these points and its singularities. Both $C_B$ and
$T_C=\pi^{-1}C_B$ are smooth by Bertini. The restriction
$T_C\to C_B$ is projective and equidimensional of relative dimension
two, since all fibres have dimension at least two and the curve
avoids the larger ones. Its general fibre is $\PP^2$, and $-N|_{T_C}$ is a relatively
ample Cartier class restricting to $\mathcal O_{\PP^2}(1)$.
The polarized scroll theorem of Fujita and Ionescu
\cite[Lemma 2.12]{Fuj}\cite{Ion} (in the relative form
\cite[Theorem 1.2]{HN}) gives a projective bundle over this curve. Only the restriction is needed.
Leray--Hirsch on $T_C$ identifies $H^3(T_C)$ with
$H^1(C_B)\cdot(-N)$ and $H^5(T_C)$ with $H^1(C_B)\cdot(-N)^2$.
Thus any class killed by $N$ restricts to zero on $T_C$.

For either positive base dimension let $\alpha\in H^3(T)$ satisfy
$N\alpha=0$. The restriction just proved and Gysin give
$\pi^*H_B\cdot\alpha=0$ for a very ample $H_B$. For large $l$ the
class $-N+l\pi^*H_B$ is ample. Its product with $\alpha$ is zero,
so hard Lefschetz gives $\alpha=0$. Duality gives equal dimensions.
\end{proof}

\begin{theorem}[Isolated positive prime]\label{isolated}
Let $f$ be admissible in either convention, and write
$\iota_j:D_j\hookrightarrow Y$ for $j\in I$. If $D_i$ meets no
\emph{other positive} prime and $a_i\ge2$, then any relation
$\sum_{j\in I}(\iota_j)_*\alpha_j=0$ in $H^5(Y,\QQ)$ with
$\alpha_j\in H^3(D_j,\QQ)$ has $\alpha_i=0$. In particular
$(\iota_i)_*$ is injective on $H^3(D_i,\QQ)$.

For $k=1$, the Taylor coefficient $\h$ is negative precisely when
$a_1=1$ and
\[
 \dim\ker G>\dim\operatorname{coker}G+q_1 .
\]
Here $G$ is the twisted $(2,3)$ map in \eqref{row}.
\end{theorem}
\begin{proof}
Set $p=f|_{D_i}$, $N=D_i|_{D_i}$ and $Z=f(D_i)$.
Adjunction gives $K_{D_i}=p^*K_X+(a_i+1)N$ since every crepant
prime has coefficient zero. Write $s=\dim Z\le3$. Form a surface
$S$ by cutting $Y$ with $s$ general pullbacks of very ample divisors
from $X$, followed by $3-s$ general very ample divisors on $Y$.
Bertini gives a smooth irreducible surface meeting the isomorphism
locus. Indeed the pullback systems remain base point free and
birational onto images of dimension at least two before each cut.

By generic smoothness choose a dense open of $Z_{\rm reg}$ over
which $D_i\to Z$ is smooth. The base cuts meet $Z$ in a nonempty
reduced finite subset of this open, namely $Z$ itself if $s=0$.
On the resulting fibres of dimension $4-s$, the remaining cuts
(none if $s=3$) give a nonempty smooth, possibly disconnected curve
by ampleness and Bertini. Thus $D_i|_S$ is reduced, with disjoint smooth
contracted components. For $H$ very ample on $X$, $f^*H|_S$ is nef and big
since $S$ maps generically finitely onto its image. Each component
$C$ is numerically nonzero and orthogonal to this class. Hence
$N\cdot C=(D_i|_S)\cdot C=C^2<0$ by the Hodge index theorem.

These conditions hold on a nonempty Zariski open in
$\mathcal P=|H|^s\times |L|^{3-s}$. Consider the universal
intersections on $Z$ (base cuts only; for $s=0$, the family is
$Z\times\mathcal P$), $Y$ and $D_i$. By properness
we may first discard tuples whose common base intersection meets the
complement of the chosen open in $Z$, then those where transversality
fails in any family. The families are now smooth of relative dimensions
$0,2,1$, respectively, so nonemptiness and the condition that $S$ meet
$f^{-1}(X_{\rm reg})$ are open. Only $S$ must be connected, an open
condition by semicontinuity of $h^0(S,\mathcal O_S)$.

Let $\mathcal I\subset D_i\times\mathcal P$ be the incidence of points
lying on all three chosen divisors. Its projection to $\mathcal P$ is dominant by
nonemptiness for general cuts. Over $D_i$ it is a fibre product of
projective bundles associated to the evaluation kernels, so the
projection to $D_i$ is open.
Thus the inverse image of the good open in $\mathcal P$ projects
onto a nonempty open in $D_i$. Through each such point passes a
smooth integral component $C$ with $K_{D_i}\cdot C=(a_i+1)N\cdot C<0$.

By self-intersection and Lemma~\ref{morilemma}, the composite
\[
 H^3(D_i,\QQ)\xrightarrow{(\iota_i)_*}H^5(Y,\QQ)
             \xrightarrow{\iota_i^*}H^5(D_i,\QQ)
 \quad\text{is the isomorphism }\alpha\mapsto c_1(N)\cup\alpha.
\]
In particular the restriction is surjective. Disjointness gives
$\iota_i^*(\iota_j)_*=0$ for $j\ne i$ in $I$, so restriction of
the relation gives $N\alpha_i=0$ and hence $\alpha_i=0$.
Complexify and take Hodge types.
For $k=1$ we have $A=0$ in \eqref{row} and
$\h=\dim\operatorname{coker}G-\dim\ker G+Q_1$.
If $a_1\ge2$ the kernel vanishes. If $a_1=1$ then $Q_1=q_1$,
giving the stated criterion.
\end{proof}

In particular $\h\ge0$ whenever the positive primes are disjoint
and all have $a_i\ge2$, even as a Taylor coefficient. The isolated
higher-discrepancy columns can be omitted when computing the kernel. Their dimensions are still
part of the joint rank. A positive prime may meet crepant primes.
For touching positive primes adjunction adds
$\sum_{j\ne i}a_j D_{ij}$, and the divisibility argument need not hold.

\section{Polynomiality, independent of the sign test}\label{division}
Work strand by strand with $\delta\ge0$, retaining the coefficient
of $v^\delta$ times a polynomial in $t$ (the terms $u^pv^{p+\delta}$).
Set $L=4-\delta$ and write
$D_J^{[\delta]}(t)=\sum_p h^{p,p+\delta}(D_J)t^p$,
abbreviated $D_J(t)$ for a fixed strand.
The strand is reciprocal of formal degree $L+1-|J|$, meaning
$P(t)=t^eP(1/t)$ with $e$ this degree. A negative formal degree
forces zero. Test $\delta=0,\ldots,4$ since the other nonempty-stratum
strands vanish or are transposes. The ambient term is polynomial.

\paragraph{One positive prime.}
For $a=a_1$ the exact test is $S_{a+1}\mid D_1(t)$ on every
strand, since $S_{a+1}$ is coprime to $t S_a$. The diagonal has
degree four and constant one, so $a\le4$. With
$D_1^{[1]}=q_1+c_1t+c_1t^2+q_1t^3$, direct division gives
\[
\begin{array}{c|cccc}
a&1&2&3&4\\ \hline
\text{condition}&\text{automatic}&c_1=2q_1&c_1=q_1&c_1=q_1=0
\end{array}
\]
For $a=1$ the full test is evaluation at $-1$
on every strand. In particular the diagonal requires
$h^{2,2}(D_1)=2h^{1,1}(D_1)-2$ and strand two requires
$h^{1,3}(D_1)=2h^{0,2}(D_1)$, with $h^{0,4}(D_1)=0$.
The odd strands vanish there automatically. The $a=2$ off-diagonal
condition alone does not supply the injectivity in Theorem~\ref{isolated}.

\subsection{Two positive primes, including coincident denominators}
Write $a=a_1\le a_2=b'$, $d=b'-a$, $A=S_{a+1}$,
$B'=S_{b'+1}$, $Z=D_{12}(t)$. $S_0=0$, $tS_{-1}=-1$.
\begin{theorem}\label{two}
Suppose $k=2$ in either convention. On the chosen strand the
correction to $H(Y)$ is polynomial exactly when
there are integral reciprocal polynomials $G_*,T,U_*$ of formal degrees
$L-d,L-a-1,L-a$ with
\begin{align*}
 D_1&=t S_{d-1}G_*+A U_*,&
 D_2&=S_{d+1}G_*+t S_a T,&
 Z&=S_d G_*+A T.
\end{align*}
The correction is $-t(S_aU_*+S_dG_*)$.
\end{theorem}
\begin{proof}
Put $G_*=(A D_2-t S_a Z)/B'$. Multiplying the correction
$F_1 D_1+F_2(D_2+F_1 Z)$ by $A$ and using
$\gcd(B',tS_{b'})=1$ proves necessity of exact division.
Since $B'\equiv S_d\bmod A$ and $tS_a\equiv-1\bmod A$,
$T=(Z-S_dG_*)/A$ is integral. The identity
$B'+t S_a S_d=A S_{d+1}$ gives $D_2$.
The remaining test is $A\mid -t S_a D_1-t S_{b'}G_*$,
equivalently $A\mid D_1-tS_{d-1}G_*$ since
$t^{a+1}\equiv1\bmod A$. This defines $U_*$. Reciprocity follows
by comparing formal degrees. For example $A D_2-tS_a Z$ has
formal degree $L+a$, and division by $B'$ leaves $L-d$. The same
subtractions and divisions give the asserted degrees of $T,U_*$,
also when $d=0$. Substitution and
$S_{b'}+tS_a S_{d-1}=A S_d$ prove the claim in both directions.
\end{proof}
For $d=0$ this means $Z=A T$ and
$D_1+D_2=A U_*+tS_aT$. The shared denominator can require a double
zero before cancellation. For $d>0$ the constants of $U_*,G_*$
are those of $D_1,D_2$ respectively. For $d=0$ the first is their
sum. Under polynomiality the diagonal therefore forces $a\le4$ and
$d\le4$. On strand one set $\lambda(j,P)=[t](S_jP)$ for reciprocal
$P$ of formal degree $3-j$. Its values are
\[
\begin{array}{c|ccccc}
j&0&1&2&3&4\\\hline
\lambda&0&P_1&2P_0&P_0&0\ (P=0).
\end{array}
\]
Here $P_i=[t^i]P$. When division succeeds, the loss $y-\h$ is
$\lambda(a,U_*)+\lambda(d,G_*)$ on this strand.
\begin{corollary}[Two-prime sign conditions]\label{pairs}
Suppose $k=2$ and $\HH$ is polynomial in $u,v$ in either convention.
If $a\ge3$ and $d\notin\{1,2\}$, then $\h\ge0$.
For $(a,b')=(4,5)$, $D_1$ maps to a point regardless of irregularity.

If $q_1=q_2=0$ and $a\ge2$, negativity requires
$(a,b')\in\{(2,3),(3,4),(4,5)\}$. Under these irregularity
assumptions the following identities hold for those three pairs
regardless of sign.
The last column gives the separate test for $\h<0$.
\[
\begin{array}{ccl}
\toprule
 (a,b') &\text{Identities from division}&\text{Negativity criterion}\\
\midrule
 (2,3) & c_1=0,\quad s_{12}=c_2 & c_2>y+r_{12}\\
 (3,4),(4,5) & c_1=r_{12}=0,\quad s_{12}=c_2 & c_2>y\\
\bottomrule
\end{array}
\]
\end{corollary}
\begin{proof}
By \eqref{closed}, Olano \cite[Theorem B]{Ola} and hard Lefschetz,
$0\le h_{\st}^{1,2}=b-Q$ and $y\ge b$. If $a\ge3$ and either
$d=0$ or $d\ge3$, the two $\lambda$ terms sum to at most $Q$,
using the constants above.

For $(4,5)$ we have $d=1$, so $S_5\mid D_1^{[0]}$.
The degree and constant term force $D_1^{[0]}=S_5$. In particular
$h^{1,1}(D_1)=1$. A positive-dimensional image would give a nonzero
nef class pulled back from an ample class on $X$ whose fourth power
vanishes since $\dim f(D_1)\le3$. This is impossible on the line
spanned by an ample class of $D_1$.

Now assume $q_1=q_2=0$, $a\ge2$.
The table gives zero loss unless $d=1$. For $d=1$ on strand one
the constants of $U_*$ and $G_*$ vanish, and their formal degrees
are $3-a$ and two. Hence
\[
 U_*=0,\qquad G_*=x t,\qquad
 T=\begin{cases}r_{12}&a=2,\\0&a=3,4.\end{cases}
\]
Indeed $T$ has formal degree $2-a$ and $Z=G_*+A T$.
Reading $D_1=A U_*$ and $D_2=S_2G_*+t S_a T$ gives
$c_1=0$, $s_{12}=c_2=x+r_{12}$, and $r_{12}=0$ if $a\ge3$.
The sign follows from $\h=y-x$.
\end{proof}
These are restrictions on data from an actual map. Division alone
supplies no contraction realizing them.

\subsection{Descending division for any number of positive primes}
Order $a_1\le\cdots\le a_k$. Put $A_j=S_{a_j+1}$,
$M_i=\prod_{j\le i}A_j$, $M_0=1$. Form the polynomial
\[
 E_i=M_{i-1}\sum_{J\subseteq\{1,\ldots,i-1\}}
 D_{J\cup\{i\}}(t)\prod_{j\in J} F_j .
\]
Thus $E_1=D_1$, $E_2=A_1D_2-tS_{a_1}D_{12}$, and
\[
 E_3=A_1A_2D_3-t(S_{a_1}A_2D_{13}+S_{a_2}A_1D_{23})
        +t^2S_{a_1}S_{a_2}D_{123}.
\]
For $E_4$ use the eight subsets of $123$, including the negative
$t^3S_{a_1}S_{a_2}S_{a_3}D_{1234}$ term. Set $P_{k+1}=0$ and divide
in descending order by
\begin{equation}\label{rec}
 P_i=(S_{a_i}E_i+P_{i+1})/A_i,\qquad i=k,\ldots,1.
\end{equation}
The correction involving at least one index $\ge i$ is
$-tP_i/M_{i-1}$, by partitioning subsets by their largest index.
Polynomiality is equivalent to zero remainder at every step.
Indeed if the whole correction is polynomial, subtract the prefix
correction, whose denominator divides $M_{i-1}$. Multiplying by
$M_{i-1}$ gives a polynomial vanishing at zero, proving polynomiality
of each $P_i$. Conversely the output is $-tP_1$. This tests repeated
cyclotomic factors with their full multiplicities.

\paragraph{Bounds with no search cutoff.}
Let $L_i$ be the monic least common multiple of
$\prod_{j\in J} A_j$ over $J\subseteq\{1,\ldots,i-1\}$ with
$D_J\ne\emptyset$, including the empty subset. On the diagonal
in the \emph{open} sum of \eqref{closed}, keep
the terms meeting $\{i,\ldots,k\}$. Under polynomiality this tail
times $L_i$ is polynomial by subtraction. At infinity the leading
term of the tail is
\[
 \#\{j\ge i:a_j=a_i\}\ t^{4-a_i}.
\]
Indeed each singleton open stratum is dense in its prime with top
diagonal coefficient one, and additional indices reduce the dimension
and increase the denominator degree. Therefore
\[
 a_i\le4+\deg L_i\le4+\sum_{j<i}a_j\le4\cdot2^{i-1}.
\]
The coarse bounds are $4,8,16,32$ through four positive primes.
Realizability imposes additional geometric requirements.

\paragraph{A second sign test with pair and triple data.}
Let $\epsilon_i=\one_{a_i=1}$ and
$\tau_{ijl}=h^{0,1}(D_{ijl})$. Under polynomiality, one has
\begin{align}
 y-\h={}&\sum_{a_i=1}(c_i-q_i)
   +\sum_{a_i\ge2}(1+\one_{a_i=2})q_i \notag\\
 &+\sum_{i<j}\big(s_{ij}-(1+\epsilon_i+\epsilon_j)r_{ij}\big)
   -\sum_{i<j<l}\tau_{ijl}.\label{dualtest}
\end{align}
To check, compute $h_{\st}^{3,4}=h_{\st}^{1,2}=b-Q$.
The singleton factor at order three is
$\one_{a_i=2}-\epsilon_i$. A singleton contributes
$-c_i+\epsilon_i c_i+(\one_{a_i=2}-\epsilon_i)q_i$ by duality on
the fourfold, a pair contributes $s_{ij}-(\epsilon_i+\epsilon_j)r_{ij}$
and a triple contributes $-\tau_{ijl}$. Rearrange using
Theorem~\ref{sign}. In particular, if all $a_i\ge2$, negativity is
equivalent to
\[
 \sum_{a_i=2}q_i+\sum_{i<j}(s_{ij}-r_{ij})
  > y-Q+\sum_{i<j<l}\tau_{ijl}.
\]
Each pair difference is nonnegative by hard Lefschetz on a smooth
threefold. Since $y\ge b\ge Q$ by hard Lefschetz and
\cite[Theorem B]{Ola}, the coefficient is nonnegative when all
$a_i\ge2$, $q_i=0$ on discrepancy two and the total pair difference
is bounded by the triple sum. Quadruple intersections still affect \eqref{rec}.

\section{A comparison with intersection cohomology}\label{ic}
Throughout this section assume $X$ terminal and $f$ strict. Thus
there are no crepant exceptional primes and
$D=\bigcup_{i\in I}D_i=f^{-1}S$ as reduced sets for $S=\Sing X$.
Write $i:S\hookrightarrow X$ and normalize the intersection complex
$\mathrm{IC}_X$ to be perverse. Write
$ih^{2,3}(X)=h^{2,3}(IH^5(X,\QQ))$ and define
\[
 \lambda_X=h^{2,3}\big(\Gr^W_5\mathbb H^0(S,i^*\mathrm{IC}_X)\big).
\]
The first two terms on the right of the following identity are
intrinsic to $X$. The last two are computed on $f$.
\begin{equation}\label{ictest}
 \h=ih^{2,3}(X)-\lambda_X+\beta_2+Q_1 .
\end{equation}
Indeed $\Gr^W_5 H^5(D)$ is the kernel of the alternating restriction
from single to double strata on $H^5$, by the proper SNC weight
spectral sequence. Its $(2,3)$ dimension is $C-e=C-R+\beta_2$ by
Poincar\'e duality, since the restriction on this type is dual to
the conjugate of $B$ in \eqref{row}. By the projective decomposition
theorem in Hodge modules \cite{Sai},
$Rf_*\QQ_Y[5]=\mathrm{IC}_X\oplus K$ with the remaining summands
supported on $S$. Here we embed $X$ in projective space and decompose
the direct image for the composite by strict support.
Taking degree zero on $X$ and on $S$ after
restriction gives $H^5(Y)$ and $H^5(D)$ by proper base change.
The $K$ terms agree and cancel on the weight-five graded pieces.
Thus $y-(C-R+\beta_2)=ih^{2,3}(X)-\lambda_X$, giving
\eqref{ictest} by Theorem~\ref{sign}. If $S$ is finite, strict support gives
$\mathcal H^0(i^*\mathrm{IC}_X)=0$, so $\h\ge0$ even as a Taylor coefficient.
For finite nonempty $S$, Olano \cite[Theorems B and D]{Ola} also
gives the $(1,q)$ and $(2,2)$ bounds since $\operatorname{codim}S=5$.
Under polynomiality all entries are then nonnegative by symmetry.
The smooth case is immediate.
Replacing $D$ by only the positive part in this proof in the presence
of crepants would lose proper base change.

\paragraph{One positive prime over a curve, strict terminal case.}
Suppose $k=m=1$, $a_1=1$, and $\dim S=1$. Then $S=f(D_1)$ is
irreducible. Since $D_1$ is normal, its map to $S$ factors through
the normalization $C_0$. Let $g_0$ be the genus of $C_0$. Choose a
smooth dense affine open $C^\circ$ of $S$, identified with its
preimage on $C_0$, over which $D_1^\circ\to C^\circ$ is smooth
with fibre $F$ and the restriction of $\mathrm{IC}_X$ has locally
constant cohomology sheaves. Write
$W_3=H^3(F,\QQ)^{\pi_1(C^\circ)}$ and $\nu=h^{1,2}(W_3)$.
For the Taylor coefficient we have
\begin{equation}\label{curve}
 \h\ge g_0-\nu,\qquad
 h^{2,2}(D_1)-h^{1,1}(D_1)\ge 2g_0\nu.
\end{equation}
Under bivariate polynomiality the second bound becomes
$h^{1,1}(D_1)-2\ge 2g_0\nu$. In this case a negative value $-l$ requires
$h^{1,1}(D_1)\ge2+2g_0(g_0+l)$.

By strictness the whole reduced fibre over a general point is $F$. It is
connected and rationally chain connected by
\cite[Corollary 1.6]{HM}, since $(X,0)$ is klt. Being smooth and
projective, it has $H^1=0$ and $h^{3,0}=0$. Leray gives
$H^1(D_1^\circ)=H^1(C^\circ)$. Restriction injects $H^1(D_1)$
into its weight-one part $H^1(C_0)$, and pullback from $C_0$
supplies that entire part. Thus $q_1=g_0$.

Strict support bounds the cohomology degrees of $i^*\mathrm{IC}_X$
by $-2$ on $C^\circ$ and by $-1$ on the remaining points.
Localization and compactly supported cohomological dimension two
on the open curve give a surjection
\[
 H_c^2(C^\circ,\mathcal H^{-2}(\mathrm{IC}_X)|_{C^\circ})
       \longrightarrow \mathbb H^0(S,i^*\mathrm{IC}_X).
\]
The local system is a summand of $R^3 f_*\QQ|_{C^\circ}$, which
is the degree-three system of the smooth proper family above by
proper base change. The source therefore has dimension at most
$\dim W_3=2\nu$ by duality on the curve and the monodromy-invariant
perfect pairing on $H^3(F)$. Here $W_3$ is a Hodge substructure
by global invariant cycles \cite{DelII}. Conjugation on the
weight-five quotient gives $\lambda_X\le\nu$. In \eqref{ictest}
we have $\beta_2=0$ and $Q_1=g_0$, proving the first bound.

For the second, lift $W_3$ to $H^3(D_1)$ as a Hodge substructure
by global invariant cycles and polarizability \cite{DelII}.
Cup with pullbacks of $H^1(C_0)$. The resulting space $M\subset H^4(D_1)$
has pairing equal up to sign to the tensor product of the base
and fibre pairings by fibre integration. The latter is nondegenerate
on $W_3$ since $H^3(F)$ is primitive ($H^1(F)=0$) and polarized.
Hence the cup map on $H^1(C_0)\otimes W_3$ is injective, with
$h^{2,2}(M)=2g_0\nu$. Let $L_0$ be ample on $D_1$. If
$\eta\in H^2(D_1)$ and $L_0\eta\in M$, its product restricts to
zero on $F$, so $\eta|_F=0$ by hard Lefschetz. Leray over the
affine curve with $H^1(F)=0$ injects $H^2(D_1^\circ)$ into
$H^2(F)$, so $\eta|_{D_1^\circ}=0$. Every base class in $H^1(C_0)$
lifts from $H_c^1(C^\circ)$ by localization. Pulling the lift back
along the proper family gives a compactly supported representative
on $D_1^\circ$. Consequently $L_0\eta$ pairs trivially with $M$,
hence is zero by nondegeneracy. Hard Lefschetz on $D_1$ gives
$h^{2,2}(D_1)-h^{1,1}(D_1)\ge2g_0\nu$. Only the final substitution
$h^{2,2}(D_1)=2h^{1,1}(D_1)-2$ uses the diagonal $a=1$ test.

\begin{samepage}
\begin{corollary}[General fibres over singular curves]\label{common}
Assume $X$ terminal, $f$ strict, and all $a_i\ge2$. Then $\dim S\le1$.
If the reduced whole fibre over a general point of each curve
component of $S$ is a single smooth threefold, then $\h\ge0$.
In particular for $k=2$ under these hypotheses on $X,f$ and the
discrepancies, negativity requires both primes to dominate the
same curve, with reducible general fibre.
\end{corollary}
\end{samepage}
\begin{proof}
Terminal singularities have codimension at least three.
A surface component of $S$ would meet two general hyperplanes
in isolated points. The cut threefold is Gorenstein by regular
sequence adjunction and normal by Serre's criterion, being
Cohen--Macaulay and smooth away from finitely many points.
At the chosen points the embedding dimension drops by at most
two from at least six, so they remain singular.
Bertini on $Y$ and all strata gives a smooth strict resolution
of the cut, with SNC boundary. Adjunction preserves the coefficients
of the surviving divisors since the two cuts are pullbacks.
Thus the threefold singularities are terminal Gorenstein, hence
isolated cDV, and admit a discrepancy-one valuation
\cite[Theorem 0.1 and Sec.~1]{Mar}. This is impossible. The displayed
boundary coefficients are at least two, and a further exceptional
valuation centred over the point has positive discrepancy over
the smooth source and centre inside that boundary.

Now assume the general-fibre hypothesis. Each curve component $C$
is dominated by a unique prime $D_i$, since two such primes would
intersect in dimension at most two over a general point.
Choose a connected smooth dense open $C^\circ\subset C$ avoiding
the other prime images, on which $\mathrm{IC}_X$ has locally constant
cohomology sheaves. By generic smoothness we may shrink $C^\circ$ so
that $p:D_i\cap f^{-1}(C^\circ)\to C^\circ$ is smooth. It is proper
and its source is $(f^{-1}(C^\circ))_{\rm red}$ by strictness.

A general hyperplane meets each curve in its chosen open. As in the
surface argument of Theorem~\ref{isolated}, cutting further by two
general very ample divisors on $Y$ gives a curve of negative $D_i$-degree
on a fibre $F$ of $p$ over one such point. This fibre is rationally chain connected
\cite[Corollary 1.6]{HM} and adjunction gives $K_F=(a_i+1)D_i|_F$.
Thus $F$ has a $K_F$-negative extremal ray, of length at least three.
In dimension three the birational case would give $2+2\ge3+3-1$ by
\cite[(1)]{HN}, a contradiction. A contraction to a point gives
$\PP^3$ or a smooth quadric by \cite{KO}. A contraction to a curve
has pure two-dimensional fibres since the base is a smooth curve.
The length inequality gives $3\ge\ell(R)\ge a_i+1\ge3$.
The relatively ample class $-D_i|_F$ thus polarizes the smooth
general surface fibre as $(\PP^2,\mathcal O(1))$ by adjunction
and \cite{KO}. The Fujita--Ionescu scroll theorem
\cite[Lemma 2.12]{Fuj}\cite{Ion} gives a $\PP^2$-bundle, and the base is
$\PP^1$ by rational chain connectedness.
Larger bases violate \eqref{length}. Hence $H^3(F)=0$.
By proper base change and invariance under reduction,
$(R^3f_*\QQ)|_{C^\circ}\simeq R^3p_*\QQ$. This local system has a zero
stalk on each connected $C^\circ$, so it vanishes there. Applying the
localization argument to these disjoint opens and the remaining finite set
gives $\lambda_X=0$. Equation~\eqref{ictest} proves the assertion.

If only one prime dominates a curve, its general fibre there is
the reduced whole fibre by strictness, smooth by generic smoothness
and connected by connectedness of the fibres of $f$. This proves
the necessity for two primes, including when primes meet over
special points only.
\end{proof}

\section{Earlier examples, refinements and open cases}\label{examples}
We illustrate the fixed-map tests on the examples of
Huang--Satriano and Dais, then compare a change of target
with a refinement of the source.

\subsection{A pencil and two examples with a point centre}
For the cubic of Huang--Satriano \cite[Theorem 6.1]{HS} write the
equation as $x_0Q_0(y)+x_1Q_1(y)+C_3(y)=0$, with two general
quadrics and a cubic in four variables $y$. Blow up the line
$y=0$. Projection to $\PP^3$ gives the resolved fourfold $W$
inside a $\PP^2$-bundle, with equation
$x_0Q_0(\xi)+x_1Q_1(\xi)+wC_3(\xi)=0$ for $y=w\xi$.
Its fibres are projective lines except over the transverse
$(2,2,3)$ complete intersection of $12$ points, where the fibre
is $\PP^2$. Off those points the kernel is a vector bundle.
The exceptional threefold $A$ at $w=0$ is the graph closure of
the pencil, hence the blowup of $\PP^3$ along the smooth elliptic
curve $C_{2,2}=V(Q_0,Q_1)$. Over $\PP^1$ this pencil has four
nodal quadrics by the determinant calculation with $\ell=1$.
The twelve points above count jumps in the other projection.
Thus
\[
 H(W)=S_2S_4+12t^2,\qquad H(A)=S_4+t(1+u+v+t).
\]
The discrepancy is one. Taking the product with $\PP^1$ gives
$S_2H(W)-tH(A)$ with diagonal $(1,2,14,14,2,1)$ and
off-diagonal part $-t^2(u+v)$, so $\h=-1$.

In the examples of Dais with parameters $(0,r+1,n)$
\cite[(5.8) and Sec.~6.2]{Dais}, $r=2,3$, start with
$x_0F_r(y)+F_{r+1}(y)=0$ in $\PP^{r+2}$ for general forms of
the indicated degrees. Projection from the point $y=0$ after
blowing it up gives $W=\Bl_{V(F_r,F_{r+1})}\PP^{r+1}$ by the graph
description. The exceptional divisor of the resolution is the
strict transform $A\simeq V(F_r)\subset\PP^{r+1}$, of discrepancy
$(r+2)-1-r=1$. The product with $(\PP^1)^n$ has polynomial
$S_2^{n-1}(S_2H(W)-tH(A))$ for $n\ge1$.
For $(0,4,1)$ the $(3,4)$ surface has $q=0$ by weak Lefschetz, so
$H^3(W)=H^5(W)=0$ and the cubic threefold gives $\h=-5$.
For $(0,3,2)$ the $(2,3)$ curve has genus four by adjunction,
$H(W)=S_4+t(1+4(u+v)+t)$ and $H(A)=S_2^2$. Thus $\h=+8$.

\paragraph{Odd-depth dimensions.}
The elliptic and cubic threefold examples have $R_-=4,20$
respectively on their product resolutions. We check surjectivity of
$H^{2j}(W,\QQ)\to H^{2j}(A,\QQ)$. For the cubic threefold,
hyperplane powers from $\PP^4$ span by weak Lefschetz and duality.
For $A=\Bl_{C_{2,2}}\PP^3$, let $h$ be the pulled back hyperplane
and $e$ the blowup divisor. Hyperplanes from $\PP^3$ and $\PP^5$
pull back to $W$ and restrict to $h$ and $2h-e$ on $A$, respectively,
since the map to the line is the pencil of quadrics through $C_{2,2}$.
These span $H^2(A)$. In degree four, $h^2$ spans the pullback summand
and $he$ spans the blowup summand $H^2(C_{2,2})(-1)$, since it is
the exceptional Gysin of the pullback of $h|_{C_{2,2}}$ of degree four.
The classes $1,h^3$ cover the remaining even degrees. By duality,
the only Gysin kernel for $A\subset W$ in each example is $H^3(A)$,
since $H^5(W)=0$ and $A$ has no other odd cohomology.
Product with $\PP^1$ doubles this kernel. These ranks are minimal
over strict resolutions of each of these terminal targets. Indeed
$U_I=X_{\rm reg}$ on every such resolution, and this one summand
occurs with multiplicity at least one, giving the entire rank on
the displayed maps.

Modifying the $(0,4,1)$ target at a smooth point and then along a
smooth plane quartic in the resulting $\PP^4$ adds $3$, giving
$\h=-2$. The Gysin map from the original prime factors through the
injective pullback on cohomology since the centres are disjoint from
it. The kernel is unchanged. For $(0,3,2)$ the ambient hyperplane
and blowup classes of $W$ restrict to the hyperplane and three times
the hyperplane on the quadric surface, since $F_3$ cuts out the
blowup centre there. Since these classes span $H^2(W)$, the image
in $H^2(A)$ is the sum-of-rulings line. Its orthogonal is the
ruling difference. This is the whole Gysin kernel by duality,
as $1$ and the hyperplane square span in degrees zero and four.
Product with $(\PP^1)^2$ gives $R_-=4$.

\paragraph{Two interacting positive primes.}
Inside $A\times\PP^1$ of the elliptic example take
$Z=E_C\times\PP^1$, where $E_C$ is the exceptional ruled surface over
the elliptic curve. Blow up the smooth source in $Z$ of codimension
two, keeping the target fixed. Discrepancies are now $(1,2)$ by
adjunction. The old divisor is unchanged up to isomorphism since
$Z$ is Cartier in it. The new one is a $\PP^1$-bundle over $Z$,
and their intersection
is $Z$ as a section. Here $q(Z)=1$, $h^{1,2}(Z)=2$.
Thus $(y,c_1,c_2,r_{12},Q_1)=(2,1,3,1,0)$. The section Gysin into the
new prime is injective by fibre integration, and the new exceptional Gysin
surjects onto the added $H^{1,2}(Z)(-1)$ by the blowup formula.
Consequently $(g,e)=(2,1)$ in \eqref{row},
$(\beta_0,\beta_1,\beta_2)=(0,1,0)$ and the answer stays $-1$.
This refinement introduces a nonzero incidence map and increases
the counts from $(1,1)$ to $(2,2)$. The minima of the fixed target
stay unchanged.

\subsection{What the counts leave open}
Theorem~\ref{exist} does not decide which labelled incidences,
local singularities, discrepancies and joint Gysin maps can occur together.
In particular its negative examples have no touching pair of
discrepancies at least two. Suppose $k=2$, $a_1,a_2\ge2$,
$q_1=q_2=0$, and $\HH$ is polynomial. In the strict terminal case,
Corollary~\ref{common} requires a common curve for negativity, and
Corollary~\ref{pairs} eliminates $(4,5)$ because $D_1$ maps to a
point. The only pairs left by these tests are $(2,3)$ and $(3,4)$.
Both require $s_{12}=c_2$ by division. To get a negative value
one would additionally need $c_2>y+r_{12}$ in the first case
or $c_2>y$ in the second. Realizing such data on a contraction or
proving that the inequalities fail requires further geometry.
The common-curve argument uses the whole reduced inverse image
of the singular locus and does not cover general pSNC maps or
maps with crepant exceptional primes.

\paragraph{Finite checks.}
The accompanying code checks sample polynomial identities,
matrix ranks and numerical substitutions in the construction. These finite tests
do not establish geometric realizability or an effective degree bound.

\paragraph{AI assistance.}
AI tools assisted with proof exploration, symbolic checks, and editing.

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\small
\paragraph{AI-use disclosure.} AI assisted with drafting, editing, and checking calculations.

\end{document}